\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The dependence on the number of paths in even theta graphs},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Extremal graph theory},
 pdfkeywords={theta graphs, Turan numbers, internally disjoint paths, random algebraic method}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Th}{\Theta}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\title{\bfseries The dependence on the number of paths\\ in even theta graphs}
\author{Bernardo Quintero\\[-1pt]
\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{December 2026}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
How many edges force a pair of vertices to be joined by $t$
internally disjoint paths of a prescribed even length $\ell$?
For every fixed even $\ell\ge4$, we prove that the answer grows
as the square root of $t$ throughout a range from logarithmic to
polynomial in the order of the graph. This improves the upper
power of Bukh and Tait for all these lengths. We count pairs of
paths with the same endpoints. When many paths join two interior
vertices, we use them to force the place at which a second path
meets a small set. When large common neighborhoods interfere with
this count, a parity argument recovers a cycle from two short
initial segments.
\end{abstract}

\section{Introduction}

How much denser can a graph be if we allow twice as many internally
disjoint paths between each pair of vertices? We ask this question
for paths of one prescribed length.

Write $\Th_{\ell,t}$ for the union of $t$ internally vertex-disjoint
paths of length $\ell$ with the same two distinct endpoints. Thus
$\Th_{\ell,2}$ is a cycle and $\Th_{2,t}=K_{2,t}$. Let $\ex(n,H)$ be
the maximum number of edges in a simple graph on $n$ vertices that
contains no copy of $H$. For fixed $\ell\ge2$ and sufficiently large
fixed $t$, Faudree and Simonovits~\cite{FS} and Conlon~\cite{C} give
\[
 \ex(n,\Th_{\ell,t})=\Theta_{\ell,t}(n^{1+1/\ell}).
\]
Our question concerns the dependence of the constants on $t$. For
length two the leading constant is $\sqrt{t-1}/2$ for fixed
$t\ge2$~\cite{F}.

Bukh and Tait~\cite[Theorems~1--3]{BT} found the power $1-1/\ell$
of $t$ for odd $\ell\ge3$. For even $\ell$ their lower and upper
powers were $1/\ell$ and $1-1/\ell$, respectively. They left open
whether their upper bound is tight for even lengths. We show
that for every even $\ell\ge4$ the upper power can be reduced.

\begin{theorem}\label{thm:upper}
For each fixed even $\ell\ge4$, uniformly for integers $2\le t\le n$,
\[
 \ex(n,\Th_{\ell,t})=
 O_\ell\left(\sqrt t\,n^{1+1/\ell}
 +t^{\ell/(\ell+1)}n^{1+1/(\ell+1)}\right).
\]
\end{theorem}

For large $t$ and then sufficiently large $n$, we save a factor
$t^{1/2-1/\ell}$ in the upper bound. The significance of the
square root becomes clear when $t$ grows with $n$.

\begin{theorem}\label{thm:lower}
For each fixed even $\ell\ge4$ there are constants $t_\ell\ge2$
and $A_\ell$ such that, uniformly for integers $t_\ell\le t\le n$,
\[
 \ex(n,\Th_{\ell,t})=\Omega_\ell\bigl(t^{2(\ell-1)/\ell^2}n^{1+1/\ell}\bigr).
\]
If moreover $t\ge A_\ell\log n$, we have the stronger bound
\[
 \ex(n,\Th_{\ell,t})=\Omega_\ell\bigl(\sqrt t\,n^{1+1/\ell}+tn\bigr).
\]
\end{theorem}

The two bounds give the following intervals for the power of $t$
multiplying $n^{1+1/\ell}$, when $t$ is large and then $n$ is
sufficiently large in terms of $t$. The intervals record inequalities.
The dependence need not be a pure power.
\[
\begin{array}{c|cc}
 \text{length} & \text{Bukh--Tait} & \text{here}\\ \hline
 4 &[1/4,3/4]&[3/8,1/2]\\
 6 &[1/6,5/6]&[5/18,1/2]\\
 8 &[1/8,7/8]&[7/32,1/2]\\
 10 &[1/10,9/10]&[9/50,1/2]\\
 12 &[1/12,11/12]&[11/72,1/2]
\end{array}
\]

When $t$ grows with $n$, comparing the two terms in
Theorem~\ref{thm:upper} gives a matching range for every even length.

\begin{corollary}\label{cor:four}
For each fixed even $\ell\ge4$, there is a constant $A_\ell$
such that
\[
 \ex(n,\Th_{\ell,t})=\Theta_\ell\bigl(\sqrt t\,n^{1+1/\ell}\bigr)
 \qquad \left(A_\ell\log n\le t\le n^{2/(\ell(\ell-1))},\quad 2\le t\le n\right).
\]
\end{corollary}
For instance, the upper endpoint is $n^{1/6}$ for length four
and $n^{1/66}$ for length twelve. The logarithm comes from a union
bound in the construction. For fixed $t$ the lower bound in the
first part of Theorem~\ref{thm:lower} still leaves a gap in the power of $t$.

The \href{https://doi.org/10.5281/zenodo.25526856}{first version}
of this paper gave Theorem~\ref{thm:lower} and improved the upper
power at lengths four and six. The matching range there concerned
length four. Here we obtain the square-root upper power and a
matching range for every even length at least four.

For small fixed $t$ the problem looks different. Verstra\"ete and
Williford~\cite{VW} constructed dense $\Th_{4,3}$-free graphs.
A subsequent remark~\cite[\S6, p.~86, second bullet]{VW} suggests
replacing every vertex of their graph by $k$ copies to obtain a
$\Th_{4,2k+1}$-free graph. For $k\ge2$ this can create the very paths
one wants to avoid, with two copies of a single vertex as endpoints.
We give the paths explicitly in Section~\ref{sec:lower}. This is
why we copy only one side of a bipartite graph.

\paragraph{Idea of the upper bound.}
If $t$ internally disjoint paths are forbidden, some $O(t)$ vertices
meet every path between two given endpoints. Splitting at one such
vertex costs a factor of $t$. Repeating this all the way to single
edges would give the old power of $t$. We instead ask how often
\emph{two} paths have the same endpoints. After a suitable restriction,
the paths that meet internally are easy to count. The other pairs
form cycles, on which we can move the endpoints of the count.

There are two ways this can work. A large common neighborhood lets
us replace a short part of the cycle by a longer path. If we can do
this often enough, we get a small set meeting each of several arcs,
and a parity argument lets us recover the cycle one piece at a time.
If common neighborhoods are small on both sides, a six-cycle
already gives useful information. For longer paths we look one
edge in from either end. A shortage of alternative paths gives a
cover. A surplus lets us force a hit next to an endpoint. Either
way, two more edges cost at most one factor of $t$.

Section~\ref{sec:reduce} reduces the upper bound to counting paths
in a graph of controlled maximum degree. Section~\ref{sec:prepare}
separates the two cases, which Sections~\ref{sec:chains}
and~\ref{sec:bounded} settle. Section~\ref{sec:lower} gives the
constructions and Section~\ref{sec:questions} states the remaining
questions. Appendix~\ref{sec:lean} describes the formal proof of
the projection lemma used in both constructions.

\section{Reducing to a path count}\label{sec:reduce}

Fix $\ell=2k\ge4$. Graphs are finite and simple. Paths have distinct
vertices, length counts edges, and a path from $u$ to $v$ is counted
in that order. All logarithms are natural. We suppress dependence on
$\ell$ in the upper bound. Put
\[
 f(n,t)=\sqrt t\,n^{1+1/\ell}
           +t^{\ell/(\ell+1)}n^{1+1/(\ell+1)} .
\]
We shall use the following statement. The constant $C$ is fixed
before choosing $D$.

\begin{lemma}\label{lem:count}
For each $C\ge1$ there is a $D$ with the following property.
If a $\Th_{\ell,t}$-free graph on $N$ vertices has at least $Nd/2$
edges and maximum degree at most $Cd$, where $t\ge2$ and
$d\ge Dt^2$, then
\begin{equation}\label{eq:d}
 d^\ell=O_{\ell,C}\bigl(Nt^{\ell/2}+Nt^\ell/d\bigr).
\end{equation}
\end{lemma}

We prove the lemma in the next three sections. First we explain
why we can afford a quadratic lower bound on $d$. Sampling handles
large $t$, while induction controls the edges incident with vertices
of unusually high degree. For a different approach to obtaining
almost-regular subgraphs, see Jiang and Longbrake~\cite{JL}.

\begin{lemma}\label{lem:sample}
For $2\le m\le n$ and $r=\lceil 8\ell(tm/n+\log m)\rceil$,
\[
 \frac{m(m-1)}{n(n-1)}\ex(n,\Th_{\ell,t})
       \le\ex(m,\Th_{\ell,r})+1.
\]
\end{lemma}
\begin{proof}
Take a uniform $m$-element sample in an extremal graph.
For each pair $u,v$ the internal vertices of a maximal packing of
$\ell$-edge paths give a cover of size at most $(\ell-1)(t-1)$.
Given that $u,v$ are sampled, any prescribed $r$ other vertices
are sampled with probability at most $(m/n)^r$.
A copy of $\Th_{\ell,r}$ with endpoints $u,v$ in the sampled
graph would require at least $r$ different members of the cover. The probability
of a copy anywhere in the sample is therefore at most
\[
 \binom m2 \binom{(\ell-1)(t-1)}r (m/n)^r
 \le m^2\left(\frac{\mathrm e(\ell-1)tm}{rn}\right)^r
 \le m^{-4},
\]
where $\mathrm e$ is the base of the natural logarithm.
Bounding the number of edges by $\binom m2$ on this exceptional
event and taking expectations proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper} from Lemma~\ref{lem:count}]
We prove by induction on $n$ the bound $Mf(n,t)$ for
$t\le n^{1/(\ell+2)}$ and $KMf(n,t)$ otherwise. We include $t>n$
in the induction, where the estimate follows from the second term
alone. We take $K,M\ge1$ and choose $M$ last.

Suppose first that $n^{1/(\ell+2)}<t\le n$. For a small fixed
$\delta>0$ take
\[
 m=\left\lfloor\delta(n/t)^{(\ell+2)/(\ell+1)}\right\rfloor< n .
\]
For bounded $m$ we have $t=\Omega(n)$, so the trivial bound suffices.
Otherwise the integer $r$ of Lemma~\ref{lem:sample} satisfies
$r\le m^{1/(\ell+2)}$. Indeed
$tm/n\le\delta^{(\ell+1)/(\ell+2)}m^{1/(\ell+2)}$ and the logarithm
is of lower order. Since $1/2\le 1-2/\ell$, both terms of
$f(m,r)$ are at most $m^{1+2/(\ell+2)}$. Sampling and induction give
\[
 \ex(n,\Th_{\ell,t})=O\bigl(Mn^2m^{-\ell/(\ell+2)}\bigr)
     =O\bigl(Mt^{\ell/(\ell+1)}n^{1+1/(\ell+1)}\bigr).
\]
This fixes $K$ independently of $M$.

Now let $t\le n^{1/(\ell+2)}$ and suppose that a graph with
$e>Mf(n,t)$ edges avoids $\Th_{\ell,t}$. Put $d=e/n$.
The second term gives $d>Mt^2$. For an integer $J>3$, fewer
than $n/J$ vertices have degree greater than $2Jd$. Call this
set $S$ and partition the remaining vertices into $J$ parts
of size at most $\lceil n/J\rceil$. We may assume $n\ge J$
by increasing $M$. The union of $S$ with any one part has
size at most $3n/J$. Summing the inductive bounds over these
unions bounds the number of edges meeting $S$ by
\[
 JKM f(3n/J,t)\le JK(3/J)^{1+1/(\ell+1)}M f(n,t)\le e/2
\]
for $J$ sufficiently large in terms of $K,\ell$.
Remove those edges and keep the isolated vertices.
Taking $C=2J$ and $M\ge D$, we can apply Lemma~\ref{lem:count}
with $N=n$. Whichever term on the right of~\eqref{eq:d}
is larger gives $e=O_{\ell,C}(f(n,t))$, a contradiction for
$M$ sufficiently large.
\end{proof}

\section{Preparing the path count}\label{sec:prepare}

Throughout the proof of Lemma~\ref{lem:count} the constants may
depend on $\ell,C$. We first pass to a bipartite graph in which
pairs on one side have few common neighbors. Write $d(u)$ for
a degree and $c(u,v)$ for a codegree.

\begin{lemma}\label{lem:side}
Let $k,t\ge2$. A bipartite $\Th_{2k,t}$-free graph $H$ has a subgraph
with at least $2e(H)/(3k-2)$ edges and a naming $X,Y$ of the parts
such that
\[
 c(x,a)\le\max\{2t-2,(k-1)t+1\}\qquad(x,a\in X,\ x\ne a).
\]
\end{lemma}
\begin{proof}
Fix one part $U$. For each $u\in U$, join two vertices of $N_H(u)$
when they have more than $(k-1)t+1$ common neighbors in $H$. Pack
vertex-disjoint paths on $k$ vertices in this auxiliary graph until no
more fit. Call the two ends of each packed path marked at $u$.

For $u'\in U\setminus\{u\}$, at most $2t-2$ marked vertices at $u$
are adjacent to $u'$. Otherwise choose $t$ packed paths each with an
end adjacent to $u'$, and orient them toward such an end. Replace
every auxiliary edge by a two-edge path through a new common neighbor.
There are $(k-1)t$ choices to make in succession. At most $(k-1)t-1$
earlier choices and $u,u'$ are forbidden at any step. Joining the
first ends to $u$ and the last ends to $u'$ gives a forbidden theta.

Now form two subgraphs. In the first keep the incidences with marked
ends. By the preceding paragraph $U$ is a permissible choice of $X$.
For the second, consider the unused vertices at each $u$. They induce
an auxiliary graph containing no path on $k$ vertices. In every
nonempty subgraph an endpoint of a longest path has degree at most
$k-2$, so it is $(k-1)$-colorable by successive removal and reinsertion.
Keep the incidences from $u$ to a largest color class. Here the part
opposite $U$ can serve as $X$, since two vertices sharing a retained
neighbor were nonadjacent in its auxiliary graph.

If $p$ paths were packed in total, the two edge counts are $2p$ and
at least $(e(H)-kp)/(k-1)$. Their maximum is at least $2e(H)/(3k-2)$.
\end{proof}

Starting with the graph of Lemma~\ref{lem:count}, take a bipartite
subgraph with at least half the edges and apply Lemma~\ref{lem:side}.
This gives a graph $G$ with $\Omega(Nd)$ edges and
\begin{equation}\label{eq:side}
 c_G(x,x')\le kt\qquad (x,x'\in X,\ x\ne x').
\end{equation}

\subsection{Two ways to use the other side}

Set $B=100\ell$. For $2\le j<\ell$ let $D_j(u)$ be the set of
$v\ne u$ joined to $u$ by at least $Bt$ internally disjoint
$j$-edge paths in $G$. We call two distinct vertices \emph{heavy}
if their codegree exceeds $Bt$. By~\eqref{eq:side} no two vertices
of $X$ are heavy.
Inside $G$ we choose a graph $H$ with $\Omega(Nd)$ edges satisfying
one of the following conditions.
\begin{enumerate}
\item[(I)] For every $xr\in E(H)$ with $x\in X$, we have a sequence
\[
  r=r_0,r_1,\ldots,r_{k-2}\quad\text{in }N_G(x)
\]
in which consecutive vertices are heavy pairs in $G$.
For fixed $x$ the sequences are vertex-disjoint, with no repetitions
inside a sequence. The vertices of $Y$ incident with $H$ are red,
and every $r_i$ with $i>0$ is blue.
\item[(II)] Both parts of $H$ have codegrees at most $Bt$ in $H$.
\end{enumerate}

When $k=2$ take (I) with $H=G$ and all of $Y$ red. Otherwise at each
$x$ pack disjoint paths on $k-1$ vertices in the graph of heavy pairs
on $N_G(x)$ until no more fit. If at least half of all incidences are
unused, the coloring argument of Lemma~\ref{lem:side} with $k-2$
colors gives (II). Otherwise order each packed path from one of
its ends. Color $Y$ independently and uniformly red or blue. Whenever
the first vertex of a packed path is red and all the others are blue,
keep just the edge from $x$ to that first vertex. Each packed path
contributes an edge with probability $2^{-(k-1)}$, so some coloring
gives (I).

\subsection{Restrictions and multiplicities}

Prune vertices of degree less than $\eta d$ from $H$ for a sufficiently
small fixed $\eta>0$. We retain $\Omega(Nd)$ edges and hence
$\Omega(Nd^\ell)$ paths of length $\ell$ starting in $Y$, by choosing
the first edge and extending greedily. The graph $G$ stays fixed.
We discard some paths in $H$, always removing both orientations and
all paths containing a discarded segment. If at any one step we
discard at most
\begin{equation}\label{eq:budget}
 \varepsilon Nd^j\quad\text{paths of length }j,
\end{equation}
the cost in paths of length $\ell$ is at most
$2(\ell+1)(Cd)^{\ell-j}\varepsilon Nd^j$.
There are only boundedly many steps. Fix $\varepsilon$ small enough
that $\Omega(Nd^\ell)$ of our paths will remain. All constants can
now depend on $\varepsilon$, and $D$ can be chosen last.
We use the minimum degree only for the initial supply of paths.
Later restrictions need only preserve that supply up to a
constant factor.

For prescribed ordered endpoints let $m$ count surviving paths of
length $j$. We often bound $\sum m^2$ over endpoint pairs.
If this sum is at most $K_0 A Nd^j$, classes with
$m>K_0 A/\varepsilon$ account for at most $\varepsilon Nd^j$ paths.
Discarding them leaves multiplicity $O(A)$. This also works for
classes specifying one of a bounded number of colors in addition to
the endpoints. In that case we sum over the colors at the end.

\begin{lemma}\label{lem:cover}
In $G$, for every $u$ we have
\begin{equation}\label{eq:weighted}
 \sum_{v\in D_2(u)} c(u,v)\le 20\ell t\,d(u).
\end{equation}
Within the allowance~\eqref{eq:budget} we may arrange that for
each $2\le j\le\ell$ and each endpoint pair, at most $Bt$ surviving
$j$-edge paths are internally disjoint.
\end{lemma}
\begin{proof}
Fix $u$ and $2\le j<\ell$. For $W_0\subseteq D_j(u)$ and any $W$
in the opposite part,
\begin{equation}\label{eq:degenerate}
 e(W_0,W)\le 10\ell t(|W_0|+|W|).
\end{equation}
Otherwise the graph between these sets has a subgraph of minimum
degree greater than $10\ell t$, by successive removal of vertices of
smaller or equal degree. Choose in this subgraph a vertex $b\ne u$
on the same side as $u$. Grow $t$ paths of length $\ell-j$ from $b$
greedily, avoiding $u$ and having only $b$ in common. Their last
vertices lie in $W_0$ by parity. Join them in turn to $u$ by
$j$-edge paths whose interiors avoid the chosen paths and all
earlier interiors. Fewer than $Bt$ vertices are forbidden at each
step, so this produces a forbidden theta.

For $W_0=D_2(u)$ and $W=N(u)$ the left side of~\eqref{eq:degenerate}
equals the sum in~\eqref{eq:weighted} and is at least $Bt|W_0|$.
Absorbing the term in $|W_0|$ gives~\eqref{eq:weighted}.

Now orient the graph of edges incident with $D_j(u)$ so that every
outdegree is at most $20\ell t$. Indeed, every nonempty subgraph
has a vertex of at most this degree by~\eqref{eq:degenerate}.
Direct its edges away from it and continue after removing it.
This orientation is chosen separately for each $u,j$.

Discard paths from $u$ ending in $v\in D_j(u)$ if the last edge
points into $v$. Given the prefix we discard at most $20\ell t$
last steps, costing $O(tNd^{j-1})$ paths over all $u$. This fits~\eqref{eq:budget} for $D$ large. For each
such $v$ the remaining penultimate vertices are outneighbors of
$v$, of which there are at most $20\ell t$. For $v\notin D_j(u)$
the assertion already holds. At length $\ell$ use the forbidden
theta itself.
\end{proof}

We will use the following counting rule. For fixed endpoints and
length, take any family of surviving paths. The internal vertices
of a maximal internally disjoint subfamily meet every path in the
family. By Lemma~\ref{lem:cover} there are $O(t)$ such vertices.
If prescribing an internal vertex and its position leaves at most
$M$ choices, the family has size $O(tM)$.

Let $M_j$ denote an available upper bound on the multiplicity of
surviving $j$-edge paths. We may specify the parts of the endpoints
when needed. The counting rule gives
\begin{equation}\label{eq:split}
 M_1=1,\qquad M_j=O\Bigl(t\max_{1\le i<j} M_iM_{j-i}\Bigr),
 \qquad M_j=O(t^{j-1}).
\end{equation}
We use the first estimate for $j\ge2$ with the best bounds already
proved for the pieces. The last, cruder estimate will help us fill
gaps in a partially specified path.

\subsection{Wedges with a unique center}

Call a two-edge path a \emph{wedge}. Many possible centers for the
same endpoints would make our counts expensive. We can discard such
wedges when codegrees on the side of their centers are small.

\begin{lemma}\label{lem:shadow}
Let $J$ be $G$ or $H$ and let $u$ be a vertex with
$c_J(u,w)\le Bt$ for all other $w$ in its part. For every fixed
$\rho>0$, if $D$ is sufficiently large, fewer than $\rho d^2$
unordered pairs in $N_J(u)$ have a second common neighbor in $J$.
\end{lemma}
\begin{proof}
On $N_J(u)$ join each such pair and color the edge by one common
neighbor other than $u$. Each color occurs on edges supported on at
most $Bt$ vertices. If there are at least $\rho d^2$ edges, some
subgraph has minimum degree at least $\rho d/C$, by pruning.
It contains $\Omega_\rho(d^{k+1})$ ordered paths of length $k$
with distinct colors. At each step avoid all previously visited
vertices and the supports of the used colors, excluding $O(t)$ choices.

Some two endpoints support $\Omega_\rho(d^{k-1})$ of these paths.
Inserting the colors gives distinct simple $\ell$-edge paths in $J$.
A maximal internally disjoint subfamily gives a cover of at most
$\ell t$ internal vertices. Prescribing an internal vertex of the
original path at one position leaves $O(d^{k-2})$ choices.
Prescribing a color at one edge leaves $O(td^{k-2})$, since at least
one end of that edge is internal and lies in the support of the color.
Thus there are only $O(t^2d^{k-2})$ paths, impossible for
$d\ge Dt^2$ with $D$ sufficiently large.
\end{proof}

In case (II) use Lemma~\ref{lem:shadow} in $H$ at every center.
We can discard all wedges whose endpoints have a second common
neighbor in $H$. In case (I) apply the lemma in $G$ at each $x\in X$.
For every surviving wedge $z,x,r$ we may require
\begin{equation}\label{eq:unique}
 N_G(z)\cap N_G(r_i)=\{x\}\qquad(0\le i\le k-2),
\end{equation}
where the sequence belongs to $xr$. Indeed $z$ differs from $r_i$
by simplicity for $i=0$ and by color otherwise. For fixed $x,i$
the map $r\mapsto r_i$ is injective, so fewer than $2\rho d^2$ ordered
wedges fail for that $x,i$. Taking $\rho$ sufficiently small puts
all these deletions within~\eqref{eq:budget}.

It remains to bound the multiplicity of paths of length $\ell$ from
$Y$ to $Y$. A bound of $O(t^{\ell/2}+t^\ell/d)$ suffices,
since at most $N^2$ ordered endpoint pairs support the
$\Omega(Nd^\ell)$ surviving paths.

\section{Lengthening paths and recovering a cycle}\label{sec:chains}

We now work in case (I). A path formed by splicing two surviving
paths need not survive. We therefore need covers that apply even
at such a splice.

\begin{lemma}\label{lem:lists}
For each even $4\le h\le\ell$ and distinct endpoints on the same
side, there is a list of $O(t)$ vertices meeting the interior of
every $h$-edge path in $H$ of the following kind. For endpoints
in $X$ we allow all such paths. For endpoints in $Y$ we require
that the first or last wedge survives.
\end{lemma}
\begin{proof}
Fix the endpoints and let $F$ be a cover of all $\ell$-edge paths
between them in $G$, with $|F|\le\ell t$ and neither endpoint in $F$.
This suffices for $h=\ell$. Otherwise let $s=(\ell-h)/2$, so
$1\le s\le k-2$. For a start in $X$ write $xr$ for the first edge.
For a start in $Y$ orient the path to begin with a surviving wedge
$z,x,r$. In both cases replace $x,r$ by the edge $x,r_s$ followed by
the two-edge steps
\[
 r_i,c_i,r_{i-1}\quad (i=s,s-1,\ldots,1),\qquad r_0=r,
\]
where $c_i$ is a common neighbor of $r_i,r_{i-1}$ in $G$.
The inserted vertices in $Y$ are blue, hence new. Each $c_i$
has more than $Bt$ choices, so we can avoid $F$, the old path
and all previous choices. The result is a simple $\ell$-edge path.

If the original path missed $F$, some $r_i$ with $i>0$ lies in $F$.
For a fixed start $x$, the vertex $r_i$ determines at most one
first neighbor $r$ by disjointness of the sequences. Add $r$
to the list. For a fixed start $z$, the vertex $r_i$ determines
at most one $x$ by~\eqref{eq:unique}. Add $x$ instead.
These additions to $F$ over both orientations cost $O(|F|)$
vertices, each internal to the path that required it.
\end{proof}

\subsection{Choosing initial segments}

Consider two $j$-edge paths $P=(p_0,\ldots,p_j)$ and
$Q=(q_0,\ldots,q_j)$ with common endpoints $x=p_0=q_0$ and
$y=p_j=q_j$, and with disjoint interiors. If we know initial
segments through $p_a$ and $q_b$, the remaining arc
runs from $p_a$ through $y$ to $q_b$. A list for this arc gives
one more vertex at a cost of $O(t)$ choices. The gap up to
that vertex can be filled using~\eqref{eq:split}. We cannot
always repeat this operation, since the next arc might have odd
length. The freedom to choose the initial segments resolves this
parity problem.

\begin{lemma}\label{lem:parity}
Let $3\le j\le\ell-1$. On the two paths above, mark one interior
position of each arc from $p_a$ through $y$ to $q_b$ with
$0\le a,b<j$ and even length at most $\ell$, excluding $a=b=0$.
The following operations recover all positions from $x$ and
two initial segments of total length at most $j-1$, suitably chosen.
\begin{enumerate}
\item When both ends of a marked arc are known, reveal its mark.
\item Between two known positions on the same path, reveal all
intermediate positions.
\end{enumerate}
\end{lemma}

\begin{proof}
Call a set of positions closed if it contains $x$ and neither
operation enlarges it. Every proper closed set consists of
two initial segments, say through $p_A$ and $q_B$, with
$0\le A,B\le j-1$. Indeed knowing $y$ reveals both paths.
Intersections of closed sets are closed.

Let $m$ be the largest even integer less than $j$.
Try all $m+1$ initial choices
\[
 (a,b)=(0,m),(1,m-1),\ldots,(m,0).
\]
For even $j$ also try $(0,j-1)$ and $(j-1,0)$.
We have an odd number of choices. We claim that each proper
closed set contains an even number of them.

If $A+B<m$, the set contains none. Otherwise the remaining arc
has length $2j-A-B\le2j-m\le\ell$. The last inequality uses
$j\le\ell-2$ when $j$ is even. This arc must have odd length,
since its interior is unknown and a mark would enlarge the set.
Thus $A+B$ is odd. The number of choices with $a+b=m$ in the set is
\[
 \min(A,m)-\max(0,m-B)+1.
\]
For odd $j$ this is $A+B-m+1$. For even $j$ the two extra choices
add exactly the terms lost when $A=j-1$ or $B=j-1$. The total
is again $A+B-m+1$, which is even.

By inclusion--exclusion an even number of choices lie in the
union of these families of choices, since every nonempty
intersection is counted by another proper closed set. Some
choice therefore lies in no proper closed set. Starting from it,
the two operations must reveal everything.
\end{proof}

\begin{lemma}\label{lem:cycle}
For $3\le j\le\ell-1$, the number of ordered pairs of surviving
$j$-edge paths as above, with disjoint interiors and
$c_G(p_{j-1},q_{j-1})\le Bt$, is
\[
 O(Nd^{j-1}t^j).
\]
\end{lemma}
\begin{proof}
For each arc of length at least four in Lemma~\ref{lem:parity},
use a hit on the list of Lemma~\ref{lem:lists}. At least one
end wedge lies entirely on $P$ or $Q$. At length two the mark
is $y$, with at most $Bt$ choices given the ends. Fix all the
marked positions, the successful initial choice and an order of
recovery. There are only boundedly many such patterns, depending
on $\ell$ alone. In particular we fix the \emph{positions}
of the hits before the count, without having to specify their
vertices in advance.

For a choice of total length $s\le j-1$, the initial segments
cost $O(Nd^s)$. Each new mark costs $O(t)$ given the ends,
and filling a gap of $b$ unknown positions costs $O(t^b)$
by~\eqref{eq:split} on a surviving segment of length $b+1$.
Of the $2j$ vertices of the cycle we knew $1+s$ at the start.
The count is therefore at most
\[
 O\bigl(Nd^s t^{2j-1-s}\bigr)=O(Nd^{j-1}t^j),
\]
since $d\ge t$.
\end{proof}

\subsection{Counting by internal positions in one part}

For a path of length $j$ let $v$ be the number of internal
positions in $Y$. Prescribing the vertex at one of these positions
will save a factor of $t$. We use this saving when the two
penultimate vertices in Lemma~\ref{lem:cycle} form a heavy pair.

First discard edges $uz$ of $H$, with $u\in X$ and $z\in Y$,
for which more than $K_1t$ other neighbors of $u$ form a heavy
pair with $z$. The sum of these counts over all incidences is at
most $\sum_{z\in Y}20\ell t\,d_G(z)=O(tNd)$ by~\eqref{eq:weighted}.
Choosing $K_1$ large enough puts this deletion within~\eqref{eq:budget}
at length one.

\begin{lemma}\label{lem:active}
In case (I) we can restrict the paths further within
\eqref{eq:budget} at each length so that for every endpoint pair
and $1\le j<\ell$ the multiplicity is
\begin{equation}\label{eq:active}
 O(t^v+t^j/d).
\end{equation}
\end{lemma}
\begin{proof}
At length one the assertion is clear. At length two use
\eqref{eq:side} for endpoints in $X$ and~\eqref{eq:unique}
for endpoints in $Y$. Assume $3\le j<\ell$ and proceed by induction.

If we prescribe the vertex at one internal position, let $\delta$
be $1$ for a position in $Y$ and $0$ otherwise. The two shorter
segments have lengths $a,b$ with $a+b=j$, and numbers $v_1,v_2$
of internal $Y$ positions with $v_1+v_2=v-\delta$. The number
of completions is at most a constant times
\begin{equation}\label{eq:two}
 (t^{v_1}+t^a/d)(t^{v_2}+t^b/d)
 \le t^{v-\delta}+3t^{j-1}/d .
\end{equation}
Here $v_1\le a-1$, $v_2\le b-1$ and $d\ge t$.

Fix a first path $P$. If $Q$ meets its interior internally,
\eqref{eq:two} allows $O(t^v+t^j/d)$ choices for $Q$.
For disjoint interiors with a heavy penultimate pair, both
penultimate vertices are in $Y$ by~\eqref{eq:side}. The edge
deletion leaves at most $K_1t$ choices for $q_{j-1}$ given
$p_{j-1},y$. Now $\delta=1$ in~\eqref{eq:two}, so we get
the same bound. There are $O(Nd^j)$ choices of $P$. Adding
Lemma~\ref{lem:cycle} for the remaining pairs gives
\[
 \sum m^2=O\bigl(Nd^j(t^v+t^j/d)\bigr).
\]
Here we sum separately for each ordered pair of endpoint parts,
since $v$ can depend on them. We apply the multiplicity restriction
of Section~\ref{sec:prepare} separately to $X\times X$ and $Y\times Y$
for even $j$, and to the two orientations for odd $j$.
This proves the induction step.
\end{proof}

For length $\ell$ and endpoints in $Y$, we have $v=k-1$.
Split at one of $O(t)$ covering vertices using~\eqref{eq:two},
which still applies since both pieces are shorter than $\ell$.
We obtain multiplicity $O(t^k+t^\ell/d)$, proving~\eqref{eq:d}
in case (I). This gives the square-root power in this case
for \emph{every} even length.

\section{Small codegrees on both sides}\label{sec:bounded}

In case (II) we have $\ell=2k\ge6$ and every surviving wedge
has a unique center in $H$. Thus $M_2=1$ and $M_3=O(t)$
by~\eqref{eq:split}. We first improve the latter estimate.
Two different paths of length three with the same endpoints
must form a six-cycle. To count these cycles it helps to know
which lengths of paths can replace a wedge.

\subsection{Labels on a six-cycle}

For even $4\le r\le\ell$ put $B_r=(100\ell)^{\ell-r}$.
Label a pair of distinct vertices $u,v$ in one part by the largest
even $r$ in this range for which $H$ contains at least $B_rt$
internally disjoint paths of length $r$ between $u,v$. Give it
label $2$ if no such $r$ exists. Write $\lambda(u,v)$ for the
label. Since $B_\ell=1$, all labels are at most $\ell-2$.
All these definitions use the graph $H$ before path restrictions.

For each pair $u,v$ and each even $r>\lambda(u,v)$ up to $\ell$,
take a cover of all $r$-edge paths in $H$ between $u,v$ by fewer
than $\ell B_rt$ internal vertices. Let $F(u,v)$ be the union
of these covers, of size $O(t)$. The label of a wedge means the
label of its endpoints.

\begin{lemma}\label{lem:replace}
If a four-edge path in $H$ from $u$ to $v$ contains a wedge of
label at least $\lambda(u,v)$, its interior meets $F(u,v)$.
\end{lemma}
\begin{proof}
Let $r$ be the label of that wedge. If $r=2$, the four-edge
path itself is covered. Otherwise suppose that it misses the
cover at length $r+2$. Replace the wedge by an $r$-edge path
whose interior avoids this cover and all vertices of the old
path. This is possible since $B_rt>\ell B_{r+2}t+5$.
We obtain an uncovered path of length $r+2$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:three}
In case (II), after a restriction within~\eqref{eq:budget},
we have $M_3=O(1+t^3/d)$.
\end{lemma}
\begin{proof}
Color each surviving three-edge path by the ordered pair of
labels of its wedges. Consider two distinct paths of the same
color from $p_0$ to $p_3$, written in cyclic order as
\[
 p_0,p_1,p_2,p_3,p_4,p_5,p_0.
\]
Indeed if the paths share an internal vertex, uniqueness of the
remaining wedge makes them equal. With indices modulo six let
$\lambda_i=\lambda(p_{i-1},p_{i+1})$ and
$F_i=F(p_{i-1},p_{i+1})$. Equal colors mean
$\lambda_1=\lambda_5$ and $\lambda_2=\lambda_4$.

Consider the four-edge arc complementary to the wedge at $p_i$.
For $i=1$ it contains the wedge at $p_5$, so its interior meets
$F_1$ by Lemma~\ref{lem:replace}. The same conclusion holds at
$i=2,4,5$ with the corresponding list. It also holds at one of
$i=0,3$, by taking the smaller of $\lambda_0,\lambda_3$.
By exchanging the common endpoints if necessary assume that it
holds at $i=0$.

First fix $p_0,p_1,p_2$ in $O(Nd^2)$ ways. The hit on $F_1$
is at $p_3,p_4$ or $p_5$. A hit at $p_3$ leaves $O(t)$ choices
for the second path by the initial bound on $M_3$. A hit at
$p_4$ determines $p_5$ by wedge uniqueness and leaves $O(t)$
choices for $p_3$ by the codegree bound. The two counts together
cost $O(t^2Nd^2)$. Apply the same argument at $i=5$. We are left
with
\[
 p_5\in F_1,\qquad p_1\in F_5 .
\]

The hit on $F_0$ is at $p_2,p_3$ or $p_4$. For a hit at $p_3$,
choose $p_1,p_0,p_5$ in $O(Nd^2)$ ways and $p_3$ from the list.
The wedges determine $p_2,p_4$. For a hit at $p_2$, first choose
$p_0,p_5,p_4$. Choose $p_1$ from $F_5$, then $p_2$ from $F_0$
and finally $p_3$ as a common neighbor of $p_2,p_4$. Each step
costs $O(t)$. A hit at $p_4$ is symmetric.

Thus ordered distinct pairs contribute $O(t^3Nd^2)$ and the
diagonal contributes $O(Nd^3)$. Restricting by multiplicity
within each of the boundedly many colors proves the lemma.
\end{proof}

For $3\le j\le\ell$ the splitting rule now gives
\begin{equation}\label{eq:old}
 M_j=O\bigl(t^{j-3}(1+t^3/d)\bigr).
\end{equation}
Indeed, for $j\ge4$ use induction on a piece of length at least
three and the crude bound on the other. The exceptional split
$2+2$ uses wedge uniqueness twice. This already proves~\eqref{eq:d}
for $\ell=6$. It also suffices at every length if $d\le t^3$,
since then $M_\ell=O(t^\ell/d)$.

\subsection{Moving one or both endpoints}

Assume now that $d\ge t^3$. We explain why two more edges cost
at most one more factor of $t$. The costly split of a path is
the one next to an endpoint. Our first choice is to move both
endpoints inwards and apply a cover to the complementary arc.
This arc can have many internally disjoint alternatives. In that
case we keep one endpoint fixed and use the alternatives themselves
to force the position of a hit.

For this argument allow $B_r=(100\ell)^{\ell-r}$ at odd lengths
as well. A pair is \emph{rich at length $r$} if at least $B_rt$
internally disjoint $r$-edge paths join it in $H$. For every pair
that is not rich at length $r$, fix a set $F_r$ of at most
$\ell B_rt$ internal vertices meeting all its $r$-edge paths.
Both richness and these sets refer to the original graph $H$.

\begin{lemma}\label{lem:move}
In case (II) with $d\ge t^3$, further restrictions within
\eqref{eq:budget} give
\begin{equation}\label{eq:move}
       M_j=O\bigl(t^{\lfloor j/2\rfloor-1}\bigr)
                \qquad(2\le j\le\ell-2).
\end{equation}
\end{lemma}

\begin{proof}
Write $a_1=0$ and $a_i=\lfloor i/2\rfloor-1$ for $i\ge2$.
We have $M_2=1$, Lemma~\ref{lem:three} gives $M_3=O(1)$,
and~\eqref{eq:split} gives $M_4=O(t)$. Suppose
$5\le j\le\ell-2$ and that the bound holds at smaller lengths.
We will use
\[
 a_{j-2}=a_j-1,\qquad
 a_i+a_{j-i}\le a_j-1\quad(2\le i\le j-2),\qquad
 a_{j-1}\le a_j.
\]
Only a split with a single edge on one side can cost too much.

For a path $P=(p_0,\ldots,p_j)$ put $u=p_1$ and $v=p_{j-1}$.
Color $P$ by the largest $r$ among $j+2,j+4,\ldots$ up to $\ell$
for which $u,v$ are rich at length $r$. Use color zero if there
is none. Color $\ell$ is impossible. All colors and covers refer
to the fixed graph $H$. Each cover $F_i(u,v)$ omits $u$ and $v$.

We first remove color $\ell-1$ if present. Put $w=p_{j-2}$.
Then $v\in F_\ell(u,w)$. Indeed, otherwise choose one of the
$B_{\ell-1}t$ paths from $u$ to $v$ avoiding $w$ and the cover
in its interior. Appending $vw$ contradicts the cover property.
Here $u\ne w$ and $B_{\ell-1}t>\ell t+1$. We can delete all
such inner segments $u,\ldots,w,v$ at a cost of
$O(tNd^{j-3})$ paths of length $j-2$, by choosing the segment
through $w$ and then $v$ from the list.

\smallskip\noindent
\emph{Color zero.}
In this case $F_{j+2}(u,v)$ exists. Delete $P$ if either
$p_0$ or $p_j$ lies in this cover. This costs $O(tNd^{j-1})$ paths,
by choosing $u,\ldots,v$, one endpoint from the cover and the
other freely.

Count ordered pairs of remaining paths of this color with common
endpoints. For a fixed $P$, a second path $Q=(q_0,\ldots,q_j)$
meeting $P$ internally has $O(t^{a_j})$ choices. Indeed,
specifying the intersection and its position $i$ on $Q$ leaves
at most $M_i M_{j-i}$ choices. Otherwise
\[
                 u,p_0,q_1,\ldots,q_{j-1},p_j,v
\]
is a simple path of length $j+2$. Some $q_i$ with $1\le i<j$
lies in the cover. For $2\le i\le j-2$ this costs
$O(tM_i M_{j-i})=O(t^{a_j})$ per $P$.

If $q_1$ is in the cover, count the two paths together.
Choose $p_1,\ldots,p_j$ in $O(Nd^{j-1})$ ways. Choose $q_1$
from the cover, then $p_0$ as a common neighbor of $u,q_1$.
These two choices cost $O(t^2)$ since $u\ne q_1$.
Complete $Q$ in at most $M_{j-1}$ ways. This gives
\[
       O(Nd^{j-1}t^2M_{j-1})=O(Nd^j t^{a_j}),
\]
using $t^2\le d$. A hit at $q_{j-1}$ has the same bound by
reversal. Restricting by the sum of squares now gives the desired
multiplicity for color zero.

\smallskip\noindent
\emph{A positive color $r\le\ell-2$.}
Here $F_{r+2}(u,v)$ exists by maximality. We first improve
the estimate for just those $(j-1)$-edge paths
\[
             R=(x,u,\ldots,v)
\]
for which the pair $u,v$ has color $r$ in the current $j$-stage.
We claim that we can arrange multiplicity $O(t^{a_j-1})$ for
these paths between $x$ and $v$. Discard $R$ when
$x\in F_{r+2}(u,v)$, at a cost of $O(tNd^{j-2})$ paths
of length $j-1$.

For a fixed remaining $R$, another such path with an internal
intersection has $O(t^{a_j-1})$ choices. Indeed the maximum of
$a_i+a_{j-1-i}$ for $1\le i\le j-2$ is at most $a_j-1$,
including $i=1,j-2$. Now take
$R'=(x,u',\ldots,v)$ with disjoint interior. We claim that
\[
                         u'\in F_{r+2}(u,v).
\]
Otherwise start at $u$, pass through $x$ to $u'$, and use
richness of $u',v$ to finish with an $r$-edge path avoiding
$u,x$ and the cover in its interior. This is possible since
$B_rt>\ell B_{r+2}t+2$. The resulting simple path of length
$r+2$ misses the cover, a contradiction.

Choose $u,\ldots,v$ in $O(Nd^{j-2})$ ways. The list gives
$O(t)$ choices for $u'$ and the codegree bound gives $O(t)$ for
$x$. The rest of $R'$ has at most $M_{j-2}$ choices. Thus
the disjoint pairs contribute
\[
        O(Nd^{j-2}t^2M_{j-2})=O(Nd^{j-1}t^{a_j-1}).
\]
Restricting by the sum of squares proves the claim. This is a
bound for the specified family of $(j-1)$-edge paths only.
For instance, when $j=5$ it gives $O(1)$ for these four-edge paths,
whereas our general bound is $M_4=O(t)$. The prefix of each
surviving $P$ of color $r$ belongs to this family. So does its
reversed suffix, since the color of $u,v$ is symmetric.

We can now split the $j$-edge paths of color $r$ using
Lemma~\ref{lem:cover}. For a hit next to an endpoint the
remaining $(j-1)$-edge piece has just been bounded by
$O(t^{a_j-1})$. For all other hits the two pieces together have
at most $M_iM_{j-i}=O(t^{a_j-1})$ choices. Multiplication by
the cover size gives $O(t^{a_j})$ in either case.

Summing over the boundedly many colors concludes the induction.
Every restriction above removes both orientations and all longer
paths containing a removed segment. The list deletions cost
$O(t/d)$ of the corresponding scale $Nd^i$ at length $i$.
There are boundedly many applications of the sum-of-squares
restriction, each with its own allowance in~\eqref{eq:budget}.
Earlier bounds persist under every deletion.
\end{proof}

\begin{proof}[Completion of Lemma~\ref{lem:count}]
In case (II) with $d\ge t^3$, one application of~\eqref{eq:split}
gives $M_{\ell-1}=O(t^{k-1})$ from Lemma~\ref{lem:move}.
Indeed the single-edge split costs $O(tM_{\ell-2})$,
and two pieces of length at least two cost at most
$O(t^{k-2})$ together with the cover. A second application gives
$M_\ell=O(t^k)$, again with the largest allowed cost at a
single-edge split. Together with~\eqref{eq:old} for $d\le t^3$
and case (I), this proves~\eqref{eq:d}.
\end{proof}

\section{Cloning one side}\label{sec:lower}

To see what can go wrong when we copy both sides, consider the
graph $G_q$ of Verstra\"ete and Williford~\cite[(1)--(3)]{VW}
for odd $q$. If $v$ is a vertex, a distinct vertex $w$ is adjacent
to it when
\[
 (w_2,w_3,w_4)=(-v_2+v_1w_1,-v_4+v_1^2w_1,-v_3+v_1w_1^2).
\]
Put
\[
 v=(0,0,0,1),\quad w_a=(a,0,-1,0),\quad
 x_a=(1,a,a^2,a+1)\qquad(a\in\mathbb F_q).
\]
Direct substitution gives $v\sim w_a\sim x_a$. As $a$ varies,
the $w_a$ are distinct and so are the $x_a$. None equals $v$,
and the two sets are disjoint. In particular $x_a=w_b$ would force $a=0$ by the
second coordinate and then fail in the fourth.

Replace every vertex by $k\ge2$ copies and every edge by all edges
between the two sets of copies. In this graph $G_q(k)$ the paths
\[
 (v,1),\ (w_a,2i-1),\ (x_a,i),\ (w_a,2i),\ (v,2)
 \quad (a\in\mathbb F_q,\ 1\le i\le\lfloor k/2\rfloor)
\]
have disjoint interiors. For $q\ge7$ their number
$q\lfloor k/2\rfloor$ is at least $2k+1$. This disproves the
avoidance assertion in~\cite[\S6]{VW}. Theorem~\ref{thm:upper}
also rules out the proposed order $k^{3/4}n^{5/4}$ with a uniform
positive lower constant as $k$ grows and then $n$ is sufficiently
large in terms of $k$.

\paragraph{Copying one part.}
Now let $\ell=2k\ge4$. Start with a bipartite graph $H$ on $X,Y$.
For a positive integer $r$, make $r$ copies of each vertex of $X$,
all with its original neighborhood. Leave $Y$ unchanged. In the
resulting graph $H[r]$ a path projects to a walk that cannot repeat
a vertex of $Y$. We call a vertex of $Y$ \emph{internal} if it occurs
on the path and is neither endpoint.

\begin{lemma}\label{lem:project}
Suppose $H$ has girth greater than $\ell=2k\ge4$. Let $B$ be a
nonnegative integer. For any two distinct vertices in the same part
of $H$, suppose every family of paths between them of lengths at most
$\ell$ with nonempty, pairwise disjoint sets of internal $Y$-vertices
has size at most $B$. Then at most $B+r$ internally disjoint paths
of length $\ell$ join any two distinct vertices of $H[r]$.
\end{lemma}
\begin{proof}
Fix two distinct endpoints in $H[r]$ and a family of internally
disjoint paths of length $\ell$ between them. Both endpoints lie
in the same part. Project each path to a walk in $H$. Its support
is a tree since it is connected and has at most $\ell$ edges.
Between consecutive occurrences of a repeated vertex $x\in X$,
the walk must have the form $x,y,x$. Indeed a longer return in
this tree would repeat its first neighbor, a vertex of $Y$.
Erase these excursions to obtain the unique simple path in the
support between the projected endpoints, possibly of length zero.

The reduced paths that contain an internal vertex of $Y$ have
pairwise disjoint sets of such vertices, since projection and
erasure do not introduce any new ones. In particular these paths
are distinct. The hypothesis bounds their number by $B$.

There are two exceptional cases. An empty reduced path means the
endpoints are copies of the same $x$. As $\ell\ge4$, each original
path then uses an internal copy of $x$. A nonempty reduced path
without an internal $Y$-vertex has length two and both endpoints
in $Y$. Its middle vertex is unique by the absence of four-cycles
in $H$, and each original path of this kind uses a copy of it.
For fixed endpoints only one exceptional case can occur. Internal
disjointness allows at most $r$ such paths, giving $B+r$ in total.
\end{proof}

The starting graphs in our two constructions have unequal parts.
For upper bounds on theta-free graphs with prescribed part sizes
see Jiang, Ma and Yepremyan~\cite{JMY}. Our construction also
requires control of paths of several lengths at once.

\subsection{When the number of paths grows}\label{sec:random}

Assume $t_\ell\le t\le n$ and $t\ge A_\ell\log n$. We take the
better of two constructions. A complete bipartite graph on $n$
vertices with smaller part of size $\lfloor t/2\rfloor$ already
gives $\Omega(tn)$ edges. Every path of length at least four uses
a vertex of that part internally, so this graph avoids $\Th_{\ell,t}$.
Put $N=\lfloor n/2\rfloor$. For $t>N^{2/\ell}$ this also gives
$\Omega_\ell(\sqrt t\,n^{1+1/\ell})$ edges.

For $t\le N^{2/\ell}$ put $r=\lfloor t/4\rfloor$ and
$m=\lfloor N/t\rfloor\ge1$. Take parts $X,Y$ of sizes $m,N$ and
include each edge independently with probability
\[
 p=\varepsilon\sqrt{t}\,N^{-1+1/\ell},
\]
where $\varepsilon>0$ is a sufficiently small constant. The bound
on $t$ gives $p\le\varepsilon N^{-1+2/\ell}\le1$. We check the
path condition of Lemma~\ref{lem:project} with $B=\lfloor t/2\rfloor$.
Recall that the family may mix different lengths.

For two fixed vertices in $X$, a path of length $2j$ has $j$ internal vertices of $Y$. Disjointness on $Y$ makes the paths edge-disjoint. The expected number of individual paths, summed over the relevant lengths, is at most
\[
 \sum_{j=1}^{k}m^{j-1}N^jp^{2j}
 \le t\sum_{j=1}^k\varepsilon^{2j}N^{-1+2j/\ell}\le 2\varepsilon^2 t.
\]
For two fixed vertices in $Y$ the first and last edges may be shared. Expose all edges incident with the endpoints first. With probability $1-o(1)$ every vertex of $Y$ has degree at most $D_Y=2\varepsilon N^{1/\ell}$ by the Chernoff bound and a union bound, since the mean is at most $D_Y/2$. For any exposure at the two endpoints with both degrees at most $D_Y$, the conditional expected number of paths of the required kind is at most
\[
 \sum_{j=2}^k D_Y^2m^{j-2}N^{j-1}p^{2j-2}
 \le 4t\sum_{j=2}^k\varepsilon^{2j}N^{-1+2j/\ell}
 \le 8\varepsilon^4 t.
\]
The first and last neighbors are chosen among the exposed neighbors. Every unexposed edge of such a path meets an internal $Y$-vertex, so these edge sets are disjoint across the family.

In either calculation let $\mu$ be the bound on the expected count. The expected number of unordered families of size $b=B+1$ is at most
$\mu^b/b!\le(\mathrm e\mu/b)^b$ by independence of their required edges, conditional on the exposure in the second case. This is at most $2^{-t/2}$ for small $\varepsilon$. Summing over endpoint pairs, and adding the probability of the degree exception once, proves the path condition with probability $1-o(1)$ for sufficiently large $A_\ell$.

The edge count is concentrated about $M_0=mNp\ge\varepsilon N^{1+1/\ell}/(2\sqrt t)$. The expected number of cycles of length at most $\ell$ is at most
\[
 \sum_{j=2}^k(mNp^2)^j\le 2\varepsilon^\ell N
\]
for large $N$. Since $M_0\ge\varepsilon N/2$, Markov's inequality bounds the
probability of more than $M_0/4$ such cycles by
$16\varepsilon^{\ell-1}$. For small $\varepsilon$ there is a realization satisfying the path condition with at least $3M_0/4$ edges and at most $M_0/4$ such cycles. Delete one edge from every short cycle. Lemma~\ref{lem:project} now applies, and $B+r<t$. Copying $X$ gives at most $N+rm\le n$ vertices and at least
$rM_0/2=\Omega_\ell(\sqrt t\, n^{1+1/\ell})$ edges. Add isolated vertices to reach $n$.

\subsection{A bound uniform down to fixed parameters}\label{sec:layers}

Below the logarithmic range the union bound may fail. We use Bukh's
random algebraic method~\cite{Bukh}, as developed by Bukh and
Conlon~\cite{BC} and Conlon~\cite{C}. As in Bukh and Tait~\cite{BT}
we take several independent graphs. We place them on separate copies
of one part. Two consecutive edges through an internal vertex in
that part now share a layer. A path of length $2k$ therefore costs
at most $k$ choices of layers in addition to the endpoint data.

\begin{lemma}\label{lem:layer}
For each even $\ell=2k\ge4$ there are positive integers $C_\ell$
and $q_\ell$ with the following property. For every prime power
$q\ge q_\ell$ and integer $1\le r\le q^{1/\ell}$, there is a
bipartite graph with $|X|=q^\ell$, $|Y|=rq^\ell$, at least
$rq^{\ell+1}/2$ edges and girth greater than $\ell$, in which at
most $C_\ell r^k$ simple paths of positive even lengths at most
$\ell$ join any two distinct vertices in the same part.
\end{lemma}
\begin{proof}
Take $X=\mathbb F_q^\ell$ and $Y$ the disjoint union of $r$ copies of $\mathbb F_q^\ell$. In each copy take $\ell-1$ independent uniform random polynomials of total degree at most $\ell s$ in $2\ell$ variables, where $s=4\ell+4$. All copies are independent. Join $x$ to a vertex in a copy if all its polynomials vanish on the coordinate pair. The edge probability is $q^{1-\ell}$, and any $\ell s$ distinct potential edges are independent. Indeed one can interpolate arbitrary values at $h$ distinct points using polynomials of degree at most $h-1$, by multiplying affine linear functions separating each point from the others.

Fix distinct endpoints, a length $2j\le\ell$ and a layer for each
internal $Y$-vertex. Let $Z$ count simple paths with these data.
We claim $\mathbb E Z^s=O_\ell(1)$. A term of the moment involves
at most $\ell s$ distinct edges. For each of the boundedly many
vertex identification patterns expose the paths in order, counting
the endpoints as already present. Split each new path at all old
vertices. A segment of length $h\ge2$ uses only new edges. A segment
of length one can be an old edge or a new edge between old vertices.
For a segment of $h$ new edges, the $h-1$ interior vertices are new,
so the number of assignments times the edge probability is at most
\[
 q^{\ell(h-1)}q^{(1-\ell)h}=q^{h-\ell}\le1.
\]
An edge already present has no further cost. The layer choices are fixed throughout this calculation.

The finite-field point-count dichotomy of Bukh and
Conlon~\cite[Lemma~2.7]{BC} gives either $Z=O_\ell(1)$ or $Z\ge q/2$
for large $q$. Indeed the edge equations define a variety of bounded
complexity in the internal coordinates. We remove the finite union of
collision loci for vertices in the same part and layer. The moment
bound puts the probability of the second alternative at
$O_\ell(q^{-s})$. There are $O_\ell(q^{2\ell}r^{k+2})$ prescriptions
including the endpoints. Since $2\ell+(k+2)/\ell<s$, with probability
$1-o(1)$ all counts are bounded by the same constant. Summing over
internal layer choices costs at most a factor $r^k$ for each length.

The expected edge count is $rq^{\ell+1}$, with variance at most its mean. The expected number of short cycles is at most
\[
 \sum_{j=2}^k r^j q^{2j}=O_\ell(r^k q^\ell)=o(rq^{\ell+1}).
\]
Indeed $r^{k-1}/q\le q^{(k-1)/\ell-1}=o(1)$, uniformly in $r$.
Concentration of the edge count and Markov's inequality therefore
allow us to delete one edge per short cycle and retain at least half
the expected number of edges, without increasing any path count.
\end{proof}

Choose $r=\lfloor c_\ell t^{1/k}\rfloor$ with $c_\ell>0$ small
enough that $C_\ell r^k+r<t$ for large $t$. For $t\le A_\ell\log n$
take $q$ the largest power of two with $2rq^\ell\le n$. Then
$q^\ell\asymp_\ell n/r$ and $r\le q^{1/\ell}$ for all sufficiently
large $n$ because $r=O_\ell((\log n)^{1/k})$.
Take the graph of Lemma~\ref{lem:layer} and copy $X$ with
multiplicity $r$ as in Lemma~\ref{lem:project}, with $B=C_\ell r^k$.
The resulting graph avoids $\Th_{\ell,t}$. Add isolated vertices
to reach $n$. The number of edges is at least
\[
 \tfrac12 r^2 q^{\ell+1}
 =\Omega_\ell\bigl(r^{1-1/\ell} n^{1+1/\ell}\bigr)
 =\Omega_\ell\bigl(t^{2(\ell-1)/\ell^2} n^{1+1/\ell}\bigr).
\]
Section~\ref{sec:random} gives the stronger bound in the rest of
the range. We may take $t_\ell$ large enough that $n\ge t_\ell$
also guarantees all the size conditions above. This proves
Theorem~\ref{thm:lower}.

\section{Further questions}\label{sec:questions}

The construction for growing $t$ suggests asking whether, for each
even $\ell\ge4$, there is a $t_\ell$ such that
\[
 \ex(n,\Th_{\ell,t})=\Theta_\ell\bigl(\sqrt t\,n^{1+1/\ell}+tn\bigr)
 \qquad(t_\ell\le t\le n).
\]
Two gaps remain. Below the logarithmic range we lack a matching
lower bound even at length four. For larger $t$ it would be useful
to replace the second term in Theorem~\ref{thm:upper} by $tn$.
For instance, at $t=n^{2/\ell}$ the two conjectured terms have the
same order, whereas the second term in our upper bound is larger.

\appendix
\section{The projection lemma in Lean}\label{sec:lean}

The formalization uses Lean~4.34.1 and Mathlib~\cite{Lean,Mathlib}.
The theorem \texttt{Theta.copy\_bound} proves
Lemma~\ref{lem:project} for a bipartite incidence relation $A$ on
two types $X,Y$. All declaration names below are in the namespace
\texttt{Theta}.

\paragraph{Paths and girth.}
A starting vertex $x_0\in X$ and a list encode a walk in pairs of edges,
\[
 x_0,\quad [(y_1,x_1),\ldots,(y_h,x_h)]
 \qquad\longleftrightarrow\qquad
 x_0,y_1,x_1,\ldots,y_h,x_h .
\]
The predicate \texttt{walk} checks both incidences of every step and
the terminal vertex. The predicate \texttt{path} requires distinct
vertices in each part. A nonempty such path has distinct endpoints
(\texttt{path\_ne}). The predicate \texttt{girthGT} excludes closed
walks of this form with $2\le h\le k$ for which $x_1,\ldots,x_h$
are distinct and $y_1,\ldots,y_h$ are distinct. Since $x_h=x_0$,
these are precisely the cycles of length at most $2k$.

For endpoints in $Y$, record the two end edges separately. Then
$h=k-1$ for a path of length $2k$. Alternation places both endpoints
of an even path in one part, so these representations suffice.
The bounds \texttt{capX} and \texttt{capY} apply to finite families
indexed by finite sets of natural numbers. Paths may have different
lengths. Their lists must be nonempty, which excludes a two-edge
path with both endpoints in $Y$. Only the internal $Y$-vertices
must be disjoint across paths. The conclusions \texttt{fromX} and
\texttt{fromY} require disjoint interiors in both parts.

\paragraph{Projection and erasure.}
The relation \texttt{clone} replaces $X$ by $X\times\{0,\ldots,r-1\}$.
Forgetting the copy indices gives a walk in $H$ (\texttt{project\_walk})
and preserves the full list of $Y$-vertices (\texttt{project\_labels}).
To see why erasing immediate returns suffices, observe that any later
$X$-vertex can be reached by a nonempty sublist of steps
(\texttt{to\_vertex}). If a step to a different $X$-vertex precedes
a simple path of fewer than $k$ steps avoiding the new $Y$-vertex,
a later return to the start would give a cycle of length at most
$2k$ (\texttt{no\_return}).

Thus \texttt{reduce\_spec} gives a simple path by deleting steps
$x,y,x$. If the reduced list is empty, every visited $X$-vertex was
the starting vertex. The lemma \texttt{core\_spec} combines projection
and erasure without increasing length or adding $Y$-vertices.
Passing to a subfamily and deleting labels preserves separation on
$Y$ (\texttt{separated\_subfamily}).

\paragraph{Counting the exceptional paths.}
Nonempty reduced lists contribute at most $B$. For endpoints in
the copied part, the first $X$-vertex after the start is internal
since $k\ge2$ (\texttt{head\_internal}). On an empty reduction it lies
over the projected start. This gives \texttt{copy\_X}. For endpoints
in $Y$, an empty reduction uses a copy of the unique common neighbor
(\texttt{common\_unique}), giving \texttt{copy\_Y}. In each case the
chosen copies are distinct and lie over a single vertex. The counting
lemma \texttt{split\_count} adds at most $r$ such indices to $B$.

\paragraph{Scope.}
The archive contains the 14 formal results supporting
Lemma~\ref{lem:project}. Theorems~\ref{thm:upper}--\ref{thm:lower},
Corollary~\ref{cor:four} and Lemmas~\ref{lem:count}--\ref{lem:move}
and~\ref{lem:layer} have written proofs only. The formal
statements and verification instructions are in
\texttt{validation/README.md} and the files linked there.

\paragraph{Disclosure.}
The author used AI in the research, Lean formalization, verification and writing of this work.

\begingroup
\small\raggedright\urlstyle{same}

\endgroup
\end{document}